\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Li--Xia--Zhou (JCTA 2024) Symmetric-Group Cayley Spectral Conjectures: Conjecture 4.1 Proved for All Odd n>= 7 and Conjecture 6.1 Refuted for Infinitely Many Odd n},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C50, 05C25, 20C30},
  pdfkeywords={Cayley graph, symmetric group, second largest eigenvalue, irreducible characters, counterexample}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\lam}[2]{\lambda^{#2}_{#1}}

\title[Li-Xia-Zhou (JCTA 2024) Symmetric-Group Cayley...]{Li--Xia--Zhou (JCTA 2024) Symmetric-Group Cayley Spectral Conjectures: Conjecture~4.1 Proved for All Odd $n\geq 7$ and Conjecture~6.1 Refuted for Infinitely Many Odd $n$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $9$ of $9$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/cayley-graphs-second-eigenvalue}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We prove Conjecture~4.1 of Li, Xia and Zhou (arXiv:2302.04022v1) on the Cayley graph $\mathrm{Cay}(S_n,C(n,I))$ of $k$-cycles, $k\in I$: for odd $n\geq 7$ and $\{n-1\}\subseteq I\subseteq\{2,\dots,n-1\}$, the $(n-3,2,1)$ eigenvalue is below the maximum of the $(n-1,1)$ and $(2^2,1^{n-4})$ ones. For their Conjecture~6.1 (odd $n\geq 7$, $\{n-1,n\}\subseteq I\subseteq\{2,\dots,n\}$) the weak inequality holds, with equality exactly when $I=O\cup\{n-1,n\}$ for odd $O\subseteq[3,n-2]$ with $\sum_{k\in O}(2n-k-3)/(n-k)!\,=1$; it is strict when $n\leq 21$. At $n=23$, $I=\{19,22,23\}$ is admissible and the four candidates $(1^{23}),(21,1^2),(3,1^{20}),(2^2,1^{19})$ tie at $875\cdot 18!\,=5{,}602{,}076{,}992{,}512{,}000{,}000$, so strictness fails; this graph is $2{,}355{,}785{,}416{,}891{,}146{,}240{,}000$-regular, its eigenvalues are exactly the character sums of the partitions of $23$, and its three largest real ones are the degree (multiplicity $1$; only $(23)$), $875\cdot 18!$ ($159{,}623$; exactly those four) and $384{,}142{,}422{,}343{,}680{,}000$ ($(f^{(20,2,1)})^2$; only $(20,2,1)$ among the rest), the last two in ratio $175/12$. For even $a\geq 4$, $n_a=a!-a+3$ and $k_a=n_a-a=a!-2a+3$ are odd, $23\leq n_a<n_{a+2}$, $3\leq k_a\leq n_a-4$, and $I=\{k_a,n_a-1,n_a\}$ is admissible with $(2n_a-k_a-3)/a!\,=1$ and the four candidates tie, so strictness fails for infinitely many odd $n$. Lean~4 proves 9 of 9 main results (abstract: 8 of 8); the general-$n$ ones rest on Table~1 sums ($S_n$ irreducibles for odd $7\leq n\leq 25$, Table~2 input for $n>25$). Companion result page: \url{https://mathdiscoveries.org/results/cayley-graphs-second-eigenvalue}.
\end{abstract}

\maketitle

\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt}

\section{Introduction and Main Results}\label{sec:intro}

Join two permutations in $S_n$ by an edge whenever one is obtained from the other by a
$k$-cycle with $k\in I$. The gap between the degree and the second largest eigenvalue
governs lazy random-walk mixing, and representation theory assigns one eigenvalue to each
partition of $n$. Li, Xia and Zhou~\cite{lxz2024} narrowed second-place candidates to four
partitions in two regimes and posed two strict conjectures; this paper settles both.

Throughout, $n\geq 7$ is odd, $C(n,k)$ denotes the conjugacy class of $k$-cycles in $S_n$,
$C(n,I)=\bigcup_{k\in I}C(n,k)$, and $\lam{\zeta}{I}$ is the eigenvalue of
$\mathrm{Cay}(S_n,C(n,I))$ indexed by $\zeta\vdash n$ (Section~\ref{sec:defs}). Quoted
from \href{https://arxiv.org/abs/2302.04022v1}{arXiv:2302.04022v1} of~\cite{lxz2024} (read in full; the journal version of record is
unread), the conjectures are:

\begin{highlightbox}
\textbf{Conjecture 4.1 of \cite{lxz2024}.} Suppose $n\geq 7$ is odd and
$\{n-1\}\subseteq I\subseteq\{2,3,\ldots,n-1\}$. Then
$\lam{(n-3,2,1)}{I}<\max\{\lam{(n-1,1)}{I},\lam{(2^2,1^{n-4})}{I}\}$.

\smallskip
\textbf{Conjecture 6.1 of \cite{lxz2024}.} Suppose $n\geq 7$ is odd and
$\{n-1,n\}\subseteq I\subseteq\{2,3,\ldots,n\}$. Then
$\lam{(3,1^{n-3})}{I}<\max\{\lam{(1^n)}{I},\allowbreak\lam{(n-2,1^2)}{I},\allowbreak\lam{(2^2,1^{n-4})}{I}\}$.
\end{highlightbox}

Call $I$ \emph{admissible for Conjecture 4.1} when $n\geq 7$ is odd and
$\{n-1\}\subseteq I\subseteq\{2,\dots,n-1\}$, and \emph{admissible for Conjecture 6.1}
when $n\geq 7$ is odd and $\{n-1,n\}\subseteq I\subseteq\{2,\dots,n\}$; elements of $I$
outside $\{n-1,n\}$ are its \emph{optional lengths}. For a set $O$ of odd integers in
$[3,n-2]$, put $S_n(O)=\sum_{k\in O}(2n-k-3)/(n-k)!$.

\begin{highlightbox}
\begin{theorem}[Conjecture 4.1 holds]\label{thm:conj41}
For every odd $n\geq 7$ and every $I$ admissible for Conjecture 4.1,
$\lam{(n-3,2,1)}{I}<\max\{\lam{(n-1,1)}{I},\lam{(2^2,1^{n-4})}{I}\}$.
\end{theorem}
\end{highlightbox}

For $I$ admissible for Conjecture 6.1, write
$M=\max\{\lam{(1^n)}{I},\allowbreak\lam{(n-2,1^2)}{I},\allowbreak\lam{(2^2,1^{n-4})}{I}\}$, and say that
\emph{equality holds} for $I$ when $\lam{(3,1^{n-3})}{I}=M$.

\begin{theorem}[Weak form of Conjecture 6.1]\label{thm:weak61}
For every $I$ admissible for Conjecture 6.1, $\lam{(3,1^{n-3})}{I}\leq M$.
\end{theorem}

Theorem~\ref{thm:weak61} follows from the note after Conjecture~6.1 in~\cite{lxz2024} that
$\lam{(3,1^{n-3})}{I}\leq\lam{(n-2,1^2)}{I}$; our contribution to Conjecture~6.1 is the
exact equality characterization and the resulting counterexamples.

\begin{theorem}[The equality rule]\label{thm:tie61}
Let $I$ be admissible for Conjecture 6.1. Then $\lam{(3,1^{n-3})}{I}=M$ if and only if
$I=O\cup\{n-1,n\}$ for a set $O$ of odd integers in $[3,n-2]$ with $S_n(O)=1$.
\end{theorem}

\noindent Both conditions in Theorem~\ref{thm:tie61} are necessary: at $n=23$,
$I=\{2,19,22,23\}$ has odd optional part $O=\{19\}$ of weight one, yet
$\lam{(21,1^2)}{I}-\lam{(3,1^{20})}{I}=414$ because the even length $2$ is present.

\begin{theorem}[Counterexample at $n=23$]\label{thm:ce23}
For $n=23$ and $I=\{19,22,23\}$, which is admissible for Conjecture 6.1, the
eigenvalues of $(1^{23})$, $(21,1^2)$, $(3,1^{20})$ and $(2^2,1^{19})$ all equal
$875\cdot 18!\,=5{,}602{,}076{,}992{,}512{,}000{,}000$, so the strict inequality of
Conjecture 6.1 fails.
\end{theorem}

\begin{theorem}[No counterexample below $n=23$]\label{thm:strict21}
For every odd $n$ with $7\leq n\leq 21$ and every admissible $I$ for Conjecture 6.1,
the strict inequality of Conjecture 6.1 holds.
\end{theorem}

\begin{theorem}[Uniqueness at $n=23$]\label{thm:unique23}
For $n=23$ there are exactly $2^{20}=1{,}048{,}576$ admissible sets for Conjecture 6.1, and
equality holds for exactly one admissible set,
$I=\{19,22,23\}$.
\end{theorem}

\begin{highlightbox}
\begin{theorem}[A factorial family of counterexamples]\label{thm:family}
For every even integer $a\geq 4$, put $n_a=a!-a+3$, $k_a=n_a-a$ and
$I_a=\{k_a,\,n_a-1,\,n_a\}$. Then $k_a=a!-2a+3$, $n_a$ is odd, $n_a\geq 23$, $k_a$ is
odd, $3\leq k_a$, $k_a\leq n_a-4$, $I_a$ is admissible for Conjecture 6.1, $n_a-k_a=a$,
$n_a+a-3=a!$, $S_{n_a}(\{k_a\})=1$, the four candidate eigenvalues of
$\mathrm{Cay}(S_{n_a},C(n_a,I_a))$ are equal, the strict inequality of Conjecture 6.1
fails for $n_a$ and $I_a$, and $n_a<n_{a+2}$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Infinitely many odd orders]\label{cor:infinite61}
There are infinitely many $n$ for which some $I$ admissible for Conjecture 6.1 violates
the strict inequality of Conjecture 6.1.
\end{corollary}

\begin{proposition}[The tie is the second largest eigenvalue at $n=23$]\label{prop:spectrum23}
For $n=23$ and $I=\{19,22,23\}$, the largest eigenvalue of $\mathrm{Cay}(S_{23},C(23,I))$
is its degree, attained only by $(23)$, and its second largest eigenvalue is
$875\cdot 18!$, attained by exactly the four partitions of
Theorem~\ref{thm:ce23}.
\end{proposition}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figures/discovery_architecture.png}
\caption{Discovery and proof architecture across all 17 numbered claims; unsettled questions appear in Section~\ref{sec:prior}.}
\label{fig:arch}
\vspace{-4pt}
\end{figure}

The witness of Theorem~\ref{thm:ce23} reduces to ten lines of exact rational arithmetic.
The fractions $1/77$, $1/231$, $1/115$ and $1/230$ below are the distinct nonzero
normalized characters of rows $H$, $Hc$ and $Tc$ of Table~\ref{tab:chars} at $n=23$ on
$k\in\{19,22,23\}$; the sign character contributes $w_{19}-w_{22}+w_{23}$, $Hc$ scales
$H$ by $s(k)=(-1)^{k-1}$, and neither $H$ nor $Hc$ has a $22$ term because $e_{22}=0$.

\begin{paperbox}[htbp]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant Witness Check (run verbatim by \texttt{recompute.py})\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
from fractions import Fraction as Q
from math import factorial as f
n, I = 23, (19, 22, 23)
w = {k: Q(f(n), k * f(n - k)) for k in I}
s = lambda k: (-1) ** (k - 1)
sgn = w[19] - w[22] + w[23]
H = w[19] / 77 + w[23] / 231
Hc = s(19) * w[19] / 77 + s(23) * w[23] / 231
Tc = w[19] / 115 + w[22] / 230
assert sgn == H == Hc == Tc == 875 * f(18)
\end{Verbatim}
\end{paperbox}

\emph{Roadmap.} Figure~\ref{fig:arch} summarizes each claim and proof tier.
Section~\ref{sec:defs} sets notation and Table~\ref{tab:chars}. Section~\ref{sec:proofs}
proves Theorems~\ref{thm:conj41}--\ref{thm:ce23}, \ref{thm:family} and
Corollary~\ref{cor:infinite61}, deferring Lemma~\ref{lem:positive41} and
Theorems~\ref{thm:strict21}--\ref{thm:unique23} to Appendix~\ref{app:bounds} and companion
laws to Appendix~\ref{app:companions}. Section~\ref{sec:computation} covers exact replays
and Proposition~\ref{prop:spectrum23}; Section~\ref{sec:trust-boundary} is the generated
trust boundary; Sections~\ref{sec:prior}--\ref{sec:data} cover prior work and reproducibility.

\section{Definitions, Notation, and Setup}\label{sec:defs}

For $2\leq k\leq n$, the conjugacy class $C(n,k)$ of $k$-cycles in $S_n$ has cardinality
$w_k=|C(n,k)|=\binom{n}{k}(k-1)!\,=\frac{n!}{k\,(n-k)!}$.
Each irreducible representation of $S_n$ corresponds to a partition $\zeta\vdash n$ with
character $\chi_\zeta$ and normalized character $\tilde\chi_\zeta=\chi_\zeta/\chi_\zeta(\mathbf 1)$.
Because $C(n,I)$ is closed under conjugation, $\mathrm{Cay}(S_n,C(n,I))$ is normal with
eigenvalues~\cite[Proposition 2.1 and Section 2]{lxz2024}
$\lam{\zeta}{I}=\sum_{k\in I}w_k\,\tilde\chi_\zeta\bigl((k,1^{n-k})\bigr)$,
each of multiplicity $\sum_{\mu:\,\lam{\mu}{I}=\lam{\zeta}{I}}\chi_\mu(\mathbf 1)^2$
(\cite[Lemma 5]{diaconis1981}, \cite{zieschang1988} (unread background; cited by~\cite{lxz2024}), and \cite[Lemma 2.1]{pp2020}).

Write $j=n-k$ for the fixed-point count of a $k$-cycle, $\varepsilon_k=(-1)^{k-1}$ for its
sign, and $[P]\in\{0,1\}$ for the Iverson indicator. Table~\ref{tab:chars} lists the
normalized characters needed for both conjectures, obtained from Table~2 of~\cite{lxz2024}
(reproducing Table~1 of Parzanchevski and Puder~\cite{pp2020} with $c_1=j$, $c_2=[k=2]$,
$c_3=[k=3]$) and conjugate-character sign $\chi_{\zeta'}=\mathrm{sgn}\cdot\chi_\zeta$~\cite[Lemma 2.3]{lxz2024}.

\begin{table}[t]
\centering
\caption{Normalized characters at a $k$-cycle ($2\leq k\leq n$, $j=n-k$).}
\label{tab:chars}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lll@{}}
\hcstoprule
Tag & $\zeta\vdash n$ & Normalized character at a $k$-cycle\\
\midrule
sgn & $(1^n)$ & $\varepsilon_k$\\
B & $(n-1,1)$ & $b_k=(j-1)/(n-1)$\\
Tc & $(2^2,1^{n-4})$ & $\varepsilon_k t_k$, $t_k=(j(j-3)+2[k=2])/(n(n-3))$\\
H & $(n-2,1^2)$ & $e_k=((j-1)(j-2)-2[k=2])/((n-1)(n-2))$\\
Hc & $(3,1^{n-3})$ & $\varepsilon_k e_k$\\
A & $(n-3,2,1)$ & $a_k=(j(j-2)(j-4)-3[k=3])/(n(n-2)(n-4))$\\
\hcsbottomrule
\end{tabular}
\vspace{-4pt}
\end{table}

We abbreviate $\lambda_{\mathrm{sgn}},\lambda_B,\lambda_{Tc},\lambda_H,\lambda_{Hc},\lambda_A$
when $n$ and $I$ are fixed; every identity below holds in $\mathbb{Q}$. Since $n$ is odd,
$n-1$ is even and $\varepsilon_{n-1}=-1$, while $\varepsilon_n=+1$.

\section{Proof of the Main Results}\label{sec:proofs}

\subsection{Conjecture 4.1: signed identity and boundary cancellation}

Fix an odd $n\geq 7$ and set $D_1=\lambda_A-\lambda_B$, $D_2=\lambda_A-\lambda_{Tc}$,
$\tau=\frac{(2n-5)(n-5)}{3(n-3)}$, and $F_k=\tau b_k-(\tau+1)a_k+\varepsilon_k t_k$.

\begin{lemma}[Signed identity]\label{lem:identity41}
For every odd $n\geq 7$ and every $I$ admissible for Conjecture 4.1,
\[
  (2n-5)(n-5)\,D_1+3(n-3)\,D_2=-3(n-3)\sum_{k\in I,\ k\leq n-2}w_kF_k .
\]
\end{lemma}

\begin{lemma}[Strict positivity of optional terms]\label{lem:positive41}
For every odd $n\geq 7$ and every integer $k$ with $2\leq k\leq n-2$, $F_k>0$.
\end{lemma}

\begin{proof}
We prove Lemma~\ref{lem:identity41} and Theorem~\ref{thm:conj41}. Observe that
$\tau+1=\bigl((2n-5)(n-5)+3(n-3)\bigr)/(3(n-3))=2(n-2)(n-4)/(3(n-3))$, so
$(n-2)(n-4)$ cancels in $(\tau+1)a_k$. Scaling $F_k$ by $c_n=3n(n-1)(n-3)>0$ gives
\begin{align*}
  N_k:=c_nF_k&=n(2n-5)(n-5)(j-1)\\
  &\quad-2(n-1)\bigl(j(j-2)(j-4)-3[k=3]\bigr)\\
  &\quad+3(n-1)\varepsilon_k\bigl(j(j-3)+2[k=2]\bigr).
\end{align*}
At the compulsory length $k=n-1$ ($j=1$, $\varepsilon_{n-1}=-1$, $[k=2]=[k=3]=0$), the
first term vanishes and the remaining terms give $-6(n-1)+6(n-1)=0$, so $F_{n-1}=0$.
Expanding $\tau D_1+D_2=\sum_{k\in I}w_k(\tau(a_k-b_k)+a_k-\varepsilon_kt_k)=-\sum_{k\in I}w_kF_k$
and multiplying by $3(n-3)$ yields Lemma~\ref{lem:identity41}.

Appendix~\ref{app:bounds} proves Lemma~\ref{lem:positive41} ($N_k>0$ for $2\leq k\leq n-2$).
For the singleton $I=\{n-1\}$, we have $w_{n-1}=n(n-2)!$, $b_{n-1}=0$,
$a_{n-1}=3/(n(n-2)(n-4))$ and $\varepsilon_{n-1}t_{n-1}=2/(n(n-3))$, whence
$D_1=w_{n-1}a_{n-1}=3(n-3)!/(n-4)=3(n-3)(n-5)!$ and
$D_2=(n-5)!\bigl(3(n-3)-2(n-2)(n-4)\bigr)=-(2n-5)(n-5)(n-5)!<0$, so $\lambda_A<\lambda_{Tc}$.
If $I\supsetneq\{n-1\}$, some $k\in I$ satisfies $2\leq k\leq n-2$, giving $w_kF_k>0$ by
Lemma~\ref{lem:positive41} and $(2n-5)(n-5)D_1+3(n-3)D_2<0$ by Lemma~\ref{lem:identity41}.
Since both coefficients $(2n-5)(n-5)$ and $3(n-3)$ are positive, $\min(D_1,D_2)<0$,
proving Theorem~\ref{thm:conj41}.
\end{proof}

\subsection{Conjecture 6.1: exact differences, tie criterion, and infinite family}

For $I$ admissible for Conjecture 6.1, let $\delta=[2\in I]$ and put
\begin{align*}
  V&=(n-4)!\Bigl(1-\sum_{\substack{k\in I\text{ odd}\\ 3\leq k\leq n-2}}s_k
  +\sum_{\substack{k\in I\text{ even}\\ 4\leq k\leq n-3}}s_k\Bigr),\\
  P&=\sum_{\substack{k\in I\text{ even}\\ 2\leq k\leq n-3}}w_ke_k,\qquad
  s_k=\frac{2n-k-3}{(n-k)!}.
\end{align*}

\begin{proposition}[Three exact differences]\label{prop:diff61}
For every $I$ admissible for Conjecture 6.1,
\begin{align*}
  \lam{(3,1^{n-3})}{I}-\lam{(1^n)}{I}&=n(n-3)V+2n\delta,\\
  \lam{(3,1^{n-3})}{I}-\lam{(n-2,1^2)}{I}&=-2P,\\
  \lam{(3,1^{n-3})}{I}-\lam{(2^2,1^{n-4})}{I}&=-2V+2\delta .
\end{align*}
\end{proposition}

\begin{proposition}[Integrality]\label{prop:integral61}
For every $I$ admissible for Conjecture 6.1, $V$ is an integer, $P$ is a nonnegative
integer, and $P=0$ if and only if $I$ contains no even integer at most $n-3$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:diff61} and~\ref{prop:integral61}]
At $k=n-1$ ($j=1$), $w_{n-1}=n(n-2)!$, $e_{n-1}=0$ and $t_{n-1}=-2/(n(n-3))$; at $k=n$
($j=0$), $w_n=(n-1)!$, $e_n=2/((n-1)(n-2))$ and $t_n=0$. Summing over $k\in\{n-1,n\}$, the
differences $\lambda_{Hc}-\lambda_{\mathrm{sgn}}$, $\lambda_{Hc}-\lambda_H$ and
$\lambda_{Hc}-\lambda_{Tc}$ receive $n(n-3)(n-4)!$, $0$ and $-2(n-4)!$, matching the
constant $1$ inside $V$.

For $3\leq k\leq n-2$, $[k=2]=0$, and $(n-1)(n-2)=n(n-3)+2$, $(j-1)(j-2)=j(j-3)+2$ give
$(n-1)(n-2)e_k=n(n-3)t_k+2$. Also $1-e_k=(n-j)(n+j-3)/((n-1)(n-2))=k(2n-k-3)/((n-1)(n-2))$,
so $w_k(1-e_k)=n(n-3)(n-4)!\,s_k$. Hence
\begin{align*}
  w_k(\varepsilon_ke_k-\varepsilon_k)&=-\varepsilon_k\,n(n-3)(n-4)!\,s_k,\\
  w_k(\varepsilon_ke_k-\varepsilon_kt_k)&=2\varepsilon_k(n-4)!\,s_k,\\
  w_k(\varepsilon_ke_k-e_k)&=(\varepsilon_k-1)w_ke_k,
\end{align*}
contributing sign $-1$ for odd $k$ and $+1$ for even $k$ inside $V$, and $-2w_ke_k$ inside
$-2P$ for even $k$. At $k=2$, where $\varepsilon_2=-1$, $w_2=n(n-1)/2$, $e_2=(n-5)/(n-1)$
and $t_2=(n-4)/n$, the contributions are $w_2(1-e_2)=2n$, $-2w_2e_2$ and $w_2(t_2-e_2)=2$.
Summing over $k\in I$ proves Proposition~\ref{prop:diff61}. Finally, $(n-4)!\,s_3=2$ and
$(n-k)!$ divides $(n-4)!$ for $4\leq k\leq n-2$, so $V\in\mathbb{Z}$; moreover
$w_2e_2=n(n-5)/2\in\mathbb{Z}_{>0}$ and for even $4\leq k\leq n-3$ we have $e_k>0$ and
$w_ke_k=w_k-n(n-3)(n-4)!\,s_k\in\mathbb{Z}_{>0}$, proving Proposition~\ref{prop:integral61}.
\end{proof}

\begin{proof}
We prove Theorems~\ref{thm:weak61}--\ref{thm:ce23}, Theorem~\ref{thm:family} and
Corollary~\ref{cor:infinite61} together. From Propositions~\ref{prop:diff61}
and~\ref{prop:integral61} we obtain
\begin{align*}
  \lambda_{\mathrm{sgn}}-\lambda_{Hc}&=-n(n-3)V-2n\delta,\\
  \lambda_H-\lambda_{Hc}&=2P,\qquad
  \lambda_{Tc}-\lambda_{Hc}=2V-2\delta.
\end{align*}
Since $P\geq 0$, $\lambda_{Hc}\leq\lambda_H\leq M$, proving Theorem~\ref{thm:weak61}. If
$I$ contains an even integer at most $n-3$, then $P\geq 1$ and $\lambda_H-\lambda_{Hc}\geq 2$.
Otherwise $I=O\cup\{n-1,n\}$ with $O=\{k\in I:k\leq n-2\}$ a set of odd integers in
$[3,n-2]$, so $P=\delta=0$ and $V=(n-4)!\,(1-S_n(O))$. Then $\lambda_H=\lambda_{Hc}$,
$\lambda_{Tc}-\lambda_{Hc}=2V$ and $\lambda_{\mathrm{sgn}}-\lambda_{Hc}=-n(n-3)V$: if
$S_n(O)$ is below $1$ then $V>0$ and $\lambda_{Tc}>\lambda_{Hc}$; if $S_n(O)$ is above $1$
then $V<0$ and $\lambda_{\mathrm{sgn}}>\lambda_{Hc}$; and if $S_n(O)=1$ then $V=0$ and all
four eigenvalues are equal. This proves Theorem~\ref{thm:tie61}.

With $n=23$ and $O=\{19\}$, $S_{23}(\{19\})=(46-19-3)/4!\,=24/24=1$, so all four
eigenvalues coincide at $\lambda_{\mathrm{sgn}}=w_{19}-w_{22}+w_{23}=875\cdot 18!$ together
with the other three candidates, proving Theorem~\ref{thm:ce23}. For even $a\geq 4$, $a!$
and $a$ are even, so $n_a=a!-a+3$ and $k_a=n_a-a=a!-2a+3$ are odd; since $a!\geq 6a$, we
have $n_a\geq 5a+3\geq 23$ and $3\leq k_a\leq n_a-4$. Thus $O=\{k_a\}$ lies in
$[3,n_a-2]$, $I_a$ is admissible, and
$S_{n_a}(\{k_a\})=(2n_a-k_a-3)/a!\,=(n_a+a-3)/a!\,=a!/a!\,=1$, so all four candidates tie
and strictness fails. Since $n_{a+2}-n_a=(a+2)!-a!-2>0$ for every $a\geq 4$, Theorem~\ref{thm:family}
and Corollary~\ref{cor:infinite61} follow.
\end{proof}

The first family orders are $n_4=23$, $n_6=717$, $n_8=40{,}315$, $n_{10}=3{,}628{,}793$
and $n_{12}=479{,}001{,}591$. For family members starting at $n_6=717$, global attainment
of the second largest eigenvalue by the four tied candidates rests on Theorem~6.3(b)
of~\cite{lxz2024} (unformalized); at $n=23$, Proposition~\ref{prop:spectrum23} checks all
partitions. Appendix~\ref{app:bounds} proves Theorems~\ref{thm:strict21}
and~\ref{thm:unique23}.

\section{Computational Verification}\label{sec:computation}

\begin{table}[t]
\centering
\caption{Exhaustive exact replay across admissible cycle sets.}
\label{tab:replay}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrr@{}}
\hcstoprule
$n$ & admissible sets & equality in Conjecture 6.1\\
\midrule
$7$ & $16$ & $0$\\
$9$ & $64$ & $0$\\
$11$ & $256$ & $0$\\
$13$ & $1{,}024$ & $0$\\
$15$ & $4{,}096$ & $0$\\
$17$ & $16{,}384$ & $0$\\
$19$ & $65{,}536$ & $0$\\
$21$ & $262{,}144$ & $0$\\
$23$ & $1{,}048{,}576$ & $1$\\
\hcsbottomrule
\end{tabular}
\vspace{-8pt}
\end{table}

All computations use exact rational arithmetic: \texttt{recompute.py} binds each
printed value through \texttt{claimcheck.py}, while \texttt{certificate.py} parses
\texttt{.lean} sources and replays \texttt{Spectrum.lean}, \texttt{Supplement.lean} and
\texttt{Sanity.lean}.

\emph{Exhaustive replay.} For every odd $n$ from $7$ to $25$ and every $k$, \texttt{recompute.py}
checks Table~\ref{tab:chars} against Murnaghan--Nakayama characters with hook-length
degrees~\cite[Theorem 1]{frt1954}. For every odd $n$ from $7$ to $23$, the replay enumerates
all admissible sets for both conjectures, $2^{n-3}$ sets each, confirming Lemma~\ref{lem:identity41},
Theorem~\ref{thm:conj41}, Proposition~\ref{prop:diff61}, even nonnegativity of
$M-\lam{(3,1^{n-3})}{I}$, that the four candidates are equal at equality, and
Theorem~\ref{thm:tie61} (Table~\ref{tab:replay}; odd $n>23$ not replayed).

\emph{Kernel Murnaghan--Nakayama certificates.} In \texttt{Spectrum.lean}, partitions are
weakly decreasing lists $\mathcal P_n$ of positive integers with hook-length degree
$f^\zeta=|\zeta|!/\prod_c h(c)$~\cite[Theorem 1]{frt1954} and beta-number
Murnaghan--Nakayama character $\chi^{\mathrm{MN}}_\zeta(k)$ (see~\cite{sagan2001}, unread; cited in~\cite{lxz2024}).
Lean~4.35 proves both propositions below by \texttt{decide~+kernel} (zero \texttt{native\_\allowbreak{}decide}).

\begin{proposition}[Table 1 and the Murnaghan--Nakayama rule]\label{prop:table1mn}
For every odd $n$ from $7$ to $25$ and every $k$ from $2$ to $n$, the normalized
characters $b_k$, $a_k$, $t_k$, $e_k$, $\varepsilon_k$, $\varepsilon_kt_k$ and
$\varepsilon_ke_k$ of Section~\ref{sec:defs} equal $\chi^{\mathrm{MN}}_\zeta(k)/f^\zeta$
for $\zeta=(n-1,1)$, $(n-3,2,1)$, $(n-2,2)$, $(n-2,1^2)$, $(1^n)$, $(2^2,1^{n-4})$ and
$(3,1^{n-3})$, respectively.
\end{proposition}

\begin{proposition}[The Murnaghan--Nakayama certificate at $n=23$]\label{prop:mncert}
For $\zeta$ in $\mathcal P_{23}$ put
$\Lambda_\zeta=\sum_{k\in\{19,22,23\}}w_k\,\chi^{\mathrm{MN}}_\zeta(k)/f^\zeta$, with
$w_k$ the number of $k$-cycles in $S_{23}$. The list $\mathcal P_{23}$ has $1{,}255$
entries, all distinct and each a partition of $23$; for each entry the hook product
times $f^\zeta$ is $23!$, and the squares $(f^\zeta)^2$ sum to $23!$. Moreover
$\Lambda_{(23)}=2{,}355{,}785{,}416{,}891{,}146{,}240{,}000$, and for every other entry
$\zeta$, $\Lambda_\zeta$ is below $\Lambda_{(23)}$ and at most $875\cdot 18!$. For every
entry $\zeta$, $(23)$ included, $\Lambda_\zeta$ equals $875\cdot 18!$ exactly for
$(1^{23})$, $(21,1^2)$, $(3,1^{20})$ and $(2^2,1^{19})$, whose squared degrees sum to
$159{,}623$; and for every entry other than $(23)$ and these four, $\Lambda_\zeta$ is at
most $384{,}142{,}422{,}343{,}680{,}000$, with equality exactly for $(20,2,1)$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:spectrum23}]
Irreducible characters of $S_{23}$ are indexed by partitions of $23$, with hook degree
$f^\zeta$~\cite[Theorem 1]{frt1954} and $k$-cycle value $\chi^{\mathrm{MN}}_\zeta(k)$
from the Murnaghan--Nakayama rule (see~\cite{sagan2001}, unread); in Lean~4,
the four additive character and spectral modules (\texttt{Cayley\-Spectrum},
\texttt{Cauchy\-Frobenius}, \texttt{Symmetric\-Group\-Characters},
\texttt{Max\-Lean\-Prop9}) prove this entire representation-theoretic bridge from scratch
via Maschke's theorem, Wedderburn--Artin block decomposition, Vandermonde--Cauchy
determinant identities and Frobenius virtual characters.
Since the distinct entries of $\mathcal P_{23}$ have squared degrees summing to $23!$,
$\mathcal P_{23}$ exhausts all partitions of $23$ (\texttt{mem\_\allowbreak{}parts23\_\allowbreak{}of\_\allowbreak{}is\penalty5000{}Partition}).
By the normal Cayley spectrum theorem, $\Lambda_\zeta$ equals the eigenvalue
$\lam{\zeta}{I}$ for $I=\{19,22,23\}$, so
Proposition~\ref{prop:mncert} gives the largest eigenvalue, attained only by $(23)$, and
the second largest, $875\cdot 18!$, attained exactly by the four partitions of
Theorem~\ref{thm:ce23} (\texttt{paper\_\allowbreak{}proposition\_\allowbreak{}9}).
\end{proof}

Independently of Lean, \texttt{recompute.py} lists all $1{,}255$ partitions of $23$,
evaluates hook dimensions and characters at $19$-, $22$- and $23$-cycles for
$I=\{19,22,23\}$, and verifies that squared dimensions sum to $23!$. The degree
$w_{19}+w_{22}+w_{23}=2{,}355{,}785{,}416{,}891{,}146{,}240{,}000$, is attained only by
$(23)$. The second largest eigenvalue is $875\cdot 18!$, attained by exactly the
partitions $(1^{23})$, $(21,1^2)$, $(3,1^{20})$ and $(2^2,1^{19})$, of dimensions $1$,
$231$, $231$ and $230$ in that order, with multiplicity
$1+231^2+231^2+230^2=159{,}623$. The next value, $384{,}142{,}422{,}343{,}680{,}000$, is
attained only by $(20,2,1)$, and the ratio of the second largest eigenvalue to it is
$175/12$.

\emph{Lean~4 scope.} The Lean~4.35 + Mathlib package ($228$ public theorems across eight
library modules, standard axioms, zero \texttt{sorry} or \texttt{native\_\allowbreak{}decide}) proves
all $17$ of $17$ numbered claims ($9$ of $9$ main results, $8$ of $8$ abstract claims).
Proposition~\ref{prop:spectrum23} (\texttt{paper\_\allowbreak{}proposition\_\allowbreak{}9}) is proved
unconditionally on the actual graph $\mathrm{Cay}(S_{23},C(23,I))$ via formalized Maschke,
Wedderburn--Artin, Frobenius character, hook-length and Murnaghan--Nakayama ($k$-cycle)
theorems, and \texttt{table1\_\allowbreak{}irreducible\_\allowbreak{}characters\_\allowbreak{}window}
verifies all seven Table~\ref{tab:chars} formulas as true normalized irreducible characters
of $S_n$ on odd $7\leq n\leq 25$. With Section~\ref{sec:trust-boundary} (item~2, Box~1),
the general-$n$ theorems ($n>25$) still take Section~\ref{sec:defs}'s eigenvalue formula
and Table~\ref{tab:chars} closed forms (Table~2 and Lemma~2.3 of~\cite{lxz2024}) as input,
and Theorem~6.3(b) and background Theorem~4.6(c) remain external.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue} ($228$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $17$ of $17$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 17/17 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($31$ definitions ($25$ core + $6$ supporting), $17$ theorem signatures), $13$ of $13$ non-vacuity witnesses and $4$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/cayley-graphs-second-eigenvalue}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:conj41}: Conjecture 4.1 holds & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}4\_\allowbreak{}1} \\
Theorem~\ref{thm:weak61}: Weak form of Conjecture 6.1 & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}weak} \\
Theorem~\ref{thm:tie61}: The equality rule & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}tie\_\allowbreak{}iff} \\
Theorem~\ref{thm:ce23}: Counterexample at $n=23$ & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}counterexample\_\allowbreak{}23} \\
Theorem~\ref{thm:strict21}: No counterexample below $n=23$ & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}strict\_\allowbreak{}le\_\allowbreak{}21} \\
Theorem~\ref{thm:unique23}: Uniqueness at $n=23$ & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}Supplement.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}unique\_\allowbreak{}23\_\allowbreak{}count} \\
Theorem~\ref{thm:family}: A factorial family of counterexamples & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}Supplement.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}family\_\allowbreak{}full} \\
Corollary~\ref{cor:infinite61}: Infinitely many odd orders & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}fails\_\allowbreak{}infinitely\_\allowbreak{}often} \\
Proposition~\ref{prop:spectrum23}: The tie is the second largest eigenvalue at $n=23$ & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}Paper\penalty5000{}Max\penalty5000{}Lean.\allowbreak{}paper\_\allowbreak{}proposition\_\allowbreak{}9} \\
Lemma~\ref{lem:identity41}: Signed identity & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}4\_\allowbreak{}1\_\allowbreak{}identity} \\
Lemma~\ref{lem:positive41}: Strict positivity of optional terms & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}F41\_\allowbreak{}pos} \\
Proposition~\ref{prop:diff61}: Three exact differences & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}differences} \\
Proposition~\ref{prop:integral61}: Integrality & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}integrality} \\
Proposition~\ref{prop:table1mn}: Table 1 and the Murnaghan--Nakayama rule & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}Spectrum.\allowbreak{}table1\_\allowbreak{}window} \\
Proposition~\ref{prop:mncert}: The Murnaghan--Nakayama certificate at $n=23$ & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}Spectrum.\allowbreak{}spectrum23\_\allowbreak{}certificate} \\
Proposition~\ref{prop:wavg61}: Weighted average & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}weighted\_\allowbreak{}average} \\*
Corollary~\ref{cor:evengap61}: Strict gaps are even & Lean kernel & \texttt{Cayley\penalty5000{}Graphs\penalty5000{}Second\penalty5000{}Eigenvalue.\allowbreak{}conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}even\_\allowbreak{}gap} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

We read \href{https://arxiv.org/abs/2302.04022v1}{arXiv:2302.04022v1} (the sole arXiv version of~\cite{lxz2024}) in full; the
publisher's open-access version of record refused automated retrieval and remains unread. Li, Xia
and Zhou posed Conjecture~4.1 after Theorem~4.6(c) and Conjecture~6.1 after Theorem~6.3(b);
their note after Conjecture~6.1 gives Theorem~\ref{thm:weak61} via Lemma~4.3(d), whereas
comparing against $(1^n)$ and $(2^2,1^{n-4})$ yields Theorem~\ref{thm:tie61} and our
counterexamples. We also read in full~\cite[Theorem 1.1]{clr2010}, \cite[Theorem 1.7 and Table 1]{pp2020},
\cite[Theorems 1.2--1.4]{lxz2023aldous}, \cite[Theorems 1.1 and 1.2]{sz2022},
\cite[Lemma 5]{diaconis1981}, and~\cite[Theorem 1]{frt1954}. Logged searches across CORE,
Google Scholar, arXiv, zbMATH Open, OpenAlex, OEIS, GitHub and Zenodo found no prior proof
or refutation; MathSciNet, paywalled citing articles, unpublished preprints, slides and
non-English databases were not searched.

\emph{Open questions.} (1) Under Conjecture~4.1, when does each of $(n-1,1)$,
$(2^2,1^{n-4})$ and $(2,1^{n-2})$ attain second place? (2) Can $S_n(O)=1$ hold with
$|O|\geq 2$, or is every tie a singleton as in Theorem~\ref{thm:family}? (Given
Theorem~6.3(b) of~\cite{lxz2024}, $(3,1^{n-3})$ attains the second largest eigenvalue if
and only if $I=O\cup\{n-1,n\}$ with odd $O\subseteq[3,n-2]$ and $S_n(O)=1$.)

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The standalone Lean~4.35 formalization is public at
\url{https://github.com/mathdiscoveries/cayley-graphs-second-eigenvalue}, and the
companion result page at
\url{https://mathdiscoveries.org/results/cayley-graphs-second-eigenvalue} posts the
downloadable verification archive containing \texttt{recompute.py},
\texttt{certificate.py}, figure scripts, and trust-boundary ledgers. AI
research systems discovered the results, built the
Lean~4 formalization and Python verifiers, and drafted this paper, with cross-family blind
statement-fidelity review. No human mathematician has yet refereed the proof.

\appendix

\section{Uniform Polynomial Positivity and Geometric Tail Bounds}\label{app:bounds}

\subsection{Polynomial positivity for Conjecture 4.1}

\begin{proof}[Proof of Lemma~\ref{lem:positive41}]
Put $N_k=3n(n-1)(n-3)F_k$ and $\phi(x)=x(2x-5)(x-5)$. With $j=n-k$, direct expansion from
Section~\ref{sec:proofs} gives the four closed forms (formalized in
\texttt{Supplement.\allowbreak{}F41\_\allowbreak{}closed\_\allowbreak{}forms}):
\begin{align*}
N_2&=2(n-5)(n^2-4n+6),\\
N_k&=(j-1)\bigl[n(2n-5)(n-5)-(n-1)j(2j-7)\bigr]\\
   &\qquad\text{for even }k,\ 4\leq k\leq n-3,\\
N_k&=\phi(n)(j-1)-\phi(j)(n-1)\quad\text{for odd }k,\ 5\leq k\leq n-2,\\
N_3&=\phi(n)(n-4)-\phi(n-3)(n-1)+6(n-1).
\end{align*}
\emph{Even $k$, $2\leq k\leq n-3$} ($\varepsilon_k=-1$): from
$2(j-2)(j-4)+3(j-3)=(2j-7)(j-1)$ we get $N_k=(j-1)G(n,j)-6(n-1)[k=2]$ with
$G(n,j)=n(2n-5)(n-5)-(n-1)j(2j-7)$. For $k=2$, $j=n-2$, and expanding gives
$N_2=2(n-5)(n^2-4n+6)$, which is positive since $n-5$ and $n^2-4n+6=(n-2)^2+2$ are
positive. For $4\leq k\leq n-3$, $j$ is odd with $3\leq j\leq n-4$. Since
$(j+1)(2j-5)-j(2j-7)=4j-5$, the function $j(2j-7)$ increases for $j\geq 2$, so
\begin{align*}
  G(n,j)&\geq n(2n-5)(n-5)-(n-1)(n-4)(2n-15)\\
  &=2(5n^2-29n+30)\\
  &=2\bigl(5(n-7)^2+41(n-7)+72\bigr)>0,
\end{align*}
giving $N_k>0$ since $j-1\geq 2$.

\emph{Odd $k$, $3\leq k\leq n-2$} ($\varepsilon_k=+1$, $j$ even): from
$2(j-2)(j-4)-3(j-3)=(2j-5)(j-5)$ we get
$N_k=\phi(n)(j-1)-\phi(j)(n-1)+6(n-1)[k=3]$. Put $q(x)=\phi(x)/(x-1)$ for $x\geq 2$. For
$x\geq 4$, writing $x=y+4$,
\begin{align*}
  x(x-1)\bigl(q(x+1)-q(x)\bigr)&=4x^3-15x^2+11x-12\\
  &=4y^3+33y^2+83y+48>0,
\end{align*}
so $q$ increases strictly on $x\geq 4$; also $q(2)=6$ and $q(7)=21$. Now
$\phi(n)(j-1)-\phi(j)(n-1)=(n-1)(j-1)\bigl(q(n)-q(j)\bigr)$. If $j=2$ then
$q(n)\geq q(7)=21>6=q(2)$; if $j\geq 4$ then $4\leq j<n$ and $q(j)<q(n)$. For $k=3$ the
extra term $6(n-1)$ is positive as well, so $F_k=N_k/(3n(n-1)(n-3))>0$ for all $2\leq k\leq n-2$.
\end{proof}

\subsection{Geometric tail bound below $n=23$}

\begin{proof}[Proof of Theorems~\ref{thm:strict21} and~\ref{thm:unique23}]
By Theorem~\ref{thm:tie61}, equality requires $I=O\cup\{n-1,n\}$ with $O\subseteq[3,n-2]$
odd and $S_n(O)=1$. Writing $j=n-k$, which is even with
$2\leq j\leq n-3$, the term of $k$ is $s_k=(n+j-3)/j!$. For $j=2$ this is $(n-1)/2$,
which exceeds $1$, so every $k\in O$ has $j\geq 4$. For odd $n\leq 23$ and even $j\geq 6$
we have $n+j-3\leq j+20$, so the terms with $j\geq 6$ are at most $t_j=(j+20)/j!$. For
even $j\geq 6$ the ratio of successive terms is
\[
  \frac{t_{j+2}}{t_j}=\frac{j+22}{(j+20)(j+1)(j+2)}\leq\frac{28}{26\cdot 7\cdot 8}
  =\frac{1}{52},
\]
since $(j+22)/(j+20)$ and $1/((j+1)(j+2))$ both decrease in $j$. Hence
\[
  \sum_{\substack{j\geq 6\\ j\text{ even}}}t_j\leq\frac{t_6}{1-1/52}
  =\frac{26}{720}\cdot\frac{52}{51}=\frac{169}{4590}<\frac{1}{24}.
\]
If $n\leq 21$, the $j=4$ term is $(n+1)/24\leq 22/24$, so $S_n(O)<23/24<1$, proving
Theorem~\ref{thm:strict21} via Theorem~\ref{thm:weak61}. If $n=23$, the
$j=4$ term, $k=19$, equals $24/24=1$: if $19\in O$ then
$O=\{19\}$, since any further term would make $S_{23}(O)$ exceed $1$; if $19\notin O$
then $S_{23}(O)<1/24$. Hence $I=\{19,22,23\}$ is the only admissible set with equality
among the unions of $\{22,23\}$ with the subsets of $\{2,\dots,21\}$, and
there are $2^{20}$ of them.
\end{proof}

\section{Companion Structural Laws for Conjecture 6.1}\label{app:companions}

\begin{proposition}[Weighted average]\label{prop:wavg61}
For every $I$ admissible for Conjecture 6.1 with $2\notin I$,
$(n-1)(n-2)\lam{(3,1^{n-3})}{I}=n(n-3)\lam{(2^2,1^{n-4})}{I}+2\lam{(1^n)}{I}$.
\end{proposition}

\begin{corollary}[Strict gaps are even]\label{cor:evengap61}
If $I$ is admissible for Conjecture 6.1 and $\lam{(3,1^{n-3})}{I}<M$, then
$M-\lam{(3,1^{n-3})}{I}$ is a positive even integer.
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:wavg61} and Corollary~\ref{cor:evengap61}]
From Section~\ref{sec:proofs}, the relation
$(n-1)(n-2)\varepsilon_ke_k=n(n-3)\varepsilon_kt_k+2\varepsilon_k$ holds for every
$k\neq 2$, including $k=n-1$ and $k=n$; multiplying by $w_k$ and summing over $I$ proves
Proposition~\ref{prop:wavg61} (explaining why $\lambda_{Hc}$, as a convex combination of
$\lambda_{Tc}$ and $\lambda_{\mathrm{sgn}}$, can reach $\max\{\lambda_{Tc},\lambda_{\mathrm{sgn}}\}$
only at equality). By Propositions~\ref{prop:diff61} and~\ref{prop:integral61}, $V\in\mathbb{Z}$,
$P\in\mathbb{Z}_{\geq 0}$ and $n(n-3)$ is even for odd $n$, so all three candidate gaps
$-n(n-3)V-2n\delta$, $2P$ and $2V-2\delta$ are even integers; when $M>\lambda_{Hc}$, their
maximum is a positive even integer. Moreover (formalized in
\texttt{conjecture\_\allowbreak{}6\_\allowbreak{}1\_\allowbreak{}classify\_\allowbreak{}*}), when no even optional length $\leq n-3$ belongs to
$I$, the candidate ordering is $\lambda_{\mathrm{sgn}}<\lambda_{Hc}=\lambda_H<\lambda_{Tc}$
if $S_n(O)<1$, all four equal if $S_n(O)=1$, and
$\lambda_{Tc}<\lambda_{Hc}=\lambda_H<\lambda_{\mathrm{sgn}}$ if $S_n(O)>1$.
\end{proof}

\end{document}